\documentclass[10pt,a4paper]{amsart}
\ifdefined\pdfmapfile
\pdfmapfile{+cm.map}
\pdfmapfile{+cmextra.map}
\pdfmapfile{+symbols.map}
\pdfmapfile{+euler.map}
\pdfmapfile{+latxfont.map}
\pdfmapfile{+lm.map}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb}
\usepackage[a4paper,textwidth=427pt,textheight=731pt,top=54pt,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\R}{\mathbf R}
\newcommand{\Z}{\mathbf Z}
\DeclareMathOperator{\covol}{covol}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\tr}{tr}
\title[Covolume obstructions in Euclidean lattices]{Covolume obstructions to simultaneous approximation in Euclidean lattices}
\author{Lucas Duchet-Annez}
\address{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\subjclass[2020]{Primary 11H06; Secondary 52C07, 11G50.}
\keywords{Stable Euclidean lattices, covolume, principal angles, rank distance}
\hypersetup{pdftitle={Covolume obstructions to simultaneous approximation in Euclidean lattices},pdfauthor={Lucas Duchet-Annez}}
\begin{document}
\begin{abstract}
We bound the mean log covolume of pairwise complementary half-rank
sublattices of a unimodular Euclidean lattice, keeping the contribution
of their integral pairwise indices. For three sublattices the bound is
sharp, with equality forcing a triangular-plane factor in the ambient
lattice. The positive lower bound persists for asymptotically
complementary triples in stable lattices. In the standard integer
metric a separate estimate bounds the rank distance to a coordinate
subspace by log covolume. We deduce a rectangle inequality for
intersections of low-cost subspaces with two tensor cylinders.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

We consider simultaneous low-covolume approximations to subspaces
in a common ambient lattice. Two complementary half-dimensional
subspaces may have zero lattice cost: take the two coordinate
halves of the standard integer lattice. A third, complementary to
both, changes the problem. In rank \(2r\), already one of the
three sublattices must have log covolume at least
\(\frac r2\log(2/\sqrt3)\). We prove a mean estimate which
also measures the pairwise indices and determines the exact
equality configurations for triples.

The real projection inequality is the classical simplex bound
for Grassmannian packings \cite[\S 5]{CHS}.
The associated half-rank isoclinic configurations are studied
in \cite{FGI}. We use the bound in a different way, passing
from projection traces to exterior volumes. The integral indices
then impose structure not visible in the real configuration.
We also give a separate obstruction specific to the standard
integer metric. The applications concern ordinary Euclidean
approximations; the motivating arithmetic rank and degree
formalism in \cite[\S\S 9--10]{RH} does not identify its degree
with the lattice cost used here.

\section{A pairwise covolume formula}

For a lattice \(A\) in a real Euclidean space, set
\(h(A)=\log\covol(A)\), with covolume measured in its real span
and \(h(0)=0\).
A lattice \(L\) is \emph{stable} if \(h(L)=0\) and
\(h(A)\ge0\) for every sublattice \(A\) \cite{SW}.
A sublattice is saturated if it equals the intersection of its
real span with \(L\).

\begin{lem}\label{lem:angle}
Let \(A,B\) be saturated sublattices of a Euclidean lattice.
List the positive principal angles \(\theta_\nu\) between their
spans after removing the common subspace. Then
\[
 h(A)+h(B)
 =h(A+B)+h(A\cap B)-\sum_\nu\log\sin\theta_\nu .
\]
Here \(A+B\) denotes the actual sum, not its saturation.
\end{lem}
\begin{proof}
The common lattice \(A\cap B\) is primitive in both factors.
Extend a basis of it in each factor and project the added
vectors off the common real span. In the remaining space the
two projected spans meet trivially. The wedge volume of their
concatenated bases is the product of their individual volumes
times \(\prod\sin\theta_\nu\), by an orthonormal principal-vector
decomposition. Restoring the common basis gives the formula.
The projected bases need not have the same size; extra
directions in the larger span contribute no angle factor.
\end{proof}

\section{Half-rank sublattices and equality}

\begin{thm}\label{thm:mean}
Let \(L\) be unimodular of rank \(2r\), \(r\ge1\), and let
\(A_1,\ldots,A_k\) be rank-\(r\) sublattices whose real spans
are pairwise complementary, with \(k\ge2\).
Let \(P_i\) be the orthogonal projections and set
\[
 b=\frac{k-2}{2(k-1)},\qquad
 x_{ij\nu}=\cos^2\theta_{ij\nu},\qquad
 I_{ij}=[L:A_i+A_j].
\]
Use a bar for the average over unordered pairs, or over the
pairs and all \(r\) angles when angles are present. Then
\begin{align}
 \frac1k\sum_i h(A_i)
 \ \ge\ &
 \frac r4\log\frac{2(k-1)}k
 +\frac12\overline{\log I_{ij}}\notag\\
 &+\frac{\|\sum_iP_i-(k/2)\mathrm{Id}\|_{\mathrm{HS}}^2}
         {8\binom{k}{2}(1-b)}
 +\frac r8\overline{(x_{ij\nu}-b)^2}.
 \label{eq:remainder}
\end{align}
\end{thm}
\begin{proof}
For complementary spans the wedge formula of
Lemma~\ref{lem:angle} applies without a saturation hypothesis,
as there is no common basis. Unimodularity gives
\[
 h(A_i)+h(A_j)=\log I_{ij}
                  -\tfrac12\sum_\nu\log(1-x_{ij\nu}).
\]
The average of the left side is twice the mean of the costs.
Put \(S=\sum_iP_i\). Using \(\tr S=kr\),
\(\tr(P_iP_j)=\sum_\nu x_{ij\nu}\), and \(P_i^2=P_i\) gives
\[
 \overline{x_{ij\nu}}-b
   =\frac{\|S-(k/2)\mathrm{Id}\|_{\mathrm{HS}}^2}
          {2r\binom{k}{2}}.
\]
The second derivative of \(f(x)=-\log(1-x)\) is at least one
for \(0\le x<1\). Hence
\(f(x)\ge f(b)+(x-b)/(1-b)+(x-b)^2/2\).
Averaging proves \eqref{eq:remainder}.
\end{proof}

Write \(\alpha=(2/\sqrt3)^{1/2}\), and let \(T\) be the
area-one triangular lattice with a basis of vectors of
length \(\alpha\) making angle \(\pi/3\).

\begin{thm}\label{thm:equality}
For \(k=3\) the sharp lower bound for either the mean or the
maximum is \(r\log\alpha\). If equality holds for either,
then, identifying \(L\) as a group with \(M\oplus M\) for a
unimodular rank-\(r\) Euclidean lattice \(M\), the squared
norm is
\begin{equation}
 \label{eq:triangular}
 \alpha^2\bigl(\|x\|_M^2+\|y\|_M^2+\langle x,y\rangle_M\bigr).
\end{equation}
The three sublattices are \((x,0),(0,y),(x,-x)\),
respectively. Equivalently, the ambient lattice factors as
\(M\otimes T\) with its tensor metric. Conversely each such
triple attains equality. If \(L\) is stable, \(M\) is stable.
\end{thm}
\begin{proof}
At equality in the leading term of \eqref{eq:remainder},
all three pairwise indices are one and all principal angles
are \(\pi/3\). The pairwise volume identities give
\(h(A_i)=r\log\alpha\) individually. Equality for the
maximum implies equality for the mean.

Write \(U,V\) for the first two spans. Their isoclinicity
identifies them by an isometry so that their cross inner
product is \(\frac12\langle x,y\rangle\) in a common Euclidean
coordinate space. Every \(z\) in the third span has a unique
expression \(x+y\) in this decomposition. Orthogonal
projection of \(z\) onto \(U^\perp\) has norm
\((\sqrt3/2)\|z\|\) by the isoclinicity of the first and third
spans. It is also the projection of \(y\), of norm
\((\sqrt3/2)\|y\|\). Exchanging \(U,V\) gives
\(\|x\|=\|y\|=\|z\|\). The cross inner product formula now
implies \(\langle x,y\rangle=-\|x\|^2\), so \(y=-x\) in the
identified coordinates.

Since \(L=A_1\oplus A_2\) and \(A_3\) is complementary to
either factor over \(\Z\), both oblique projections from
\(A_3\) are lattice isomorphisms. The two coordinate copies
of \(A_1,A_2\) therefore agree. Rescale their common
metric by the factor \(\alpha^{-1}\) on lengths to obtain
\(M\), which is unimodular by the individual volume formula.
This gives \eqref{eq:triangular}. Conversely the Gram matrix
in \eqref{eq:triangular} gives ambient covolume one and
covolume \(\alpha^r\) on all three factors. If \(L\) is
stable, then any lattice \(B\subseteq M\) satisfies
\(\covol(B\otimes T)=\covol(B)^2\ge1\).
\end{proof}

The sharp example \(M=\Z^r\) in the standard metric is stable:
\(T\) is stable (its shortest length is \(\alpha>1\)), and
orthogonal sums of stable lattices are stable. For the latter
assertion project a sublattice onto the first factor and use
the multiplicative covolume formula with the kernel in the
other factor. The projected lattice lies in the first factor,
so the two covolumes in the product are at least one.

\section{Asymptotically complementary triples}

\begin{cor}\label{cor:approx}
Let \(N\to\infty\) and let \(L_N\) be Euclidean lattices
with \(\rk L_N=wN+o(N)\), \(w>0\). Assume a uniform lower
bound \(h(B)\ge-o(N)\) on saturated sublattices of \(L_N\).
If three sublattices \(A_{i,N}\) have ranks \(wN/2+o(N)\)
and pairwise intersection ranks \(o(N)\), then
\[
 \liminf_{N\to\infty}\frac{1}{N}\max_i h(A_{i,N})
       \ge\frac w4\log(2/\sqrt3).
\]
\end{cor}
\begin{proof}
Saturation only decreases cost and preserves the ranks in the
hypotheses. Put \(n=\rk L_N\). Cauchy--Schwarz on the
eigenvalues of \(\sum_iP_i\) shows that some pair has
\(\tr(P_iP_j)\ge n/8-o(n)\).
Removing the \(o(n)\) zero angles leaves \(n/2+o(n)\)
angles of mean squared cosine at least \(1/4-o(1)\).
The actual sum has cost at least that of its saturation.
Using the lower bounds for the sum and the intersection in
Lemma~\ref{lem:angle}, followed by Jensen's inequality for
\(-\log(1-x)\), gives a sum of the two costs at least
\((n/4)\log(4/3)-o(N)\). At least one of the two costs is
at least half that amount.
\end{proof}

In particular a family of kernels of three disjoint
half-width restrictions cannot have simultaneous approximants
of cost \(o(N)\) if the approximants live in such lattices
and preserve ranks and intersections up to \(o(N)\).
This is a one-axis obstruction; it needs no tensor comparison.
It does not apply when the logarithmic size has an independent
normalization. For example, replacing \(h/N\) by \(h/(ND_N)\)
with \(D_N\to\infty\) makes the sharp examples above cost
\(o(1)\) in the new units.

\section{Coordinate proximity in the standard metric}

For subspaces \(U,V\) in a common vector space set
\(d(U,V)=\dim U+\dim V-2\dim(U\cap V)\).
For a rational subspace of a standard Euclidean integer
lattice write \(h(U)\) for the log covolume of its saturation.

\begin{lem}\label{lem:coord}
Every rational \(U\subseteq\R^m\) of rank \(r\) admits a
coordinate \(r\)-plane \(C\) such that
\[
 d(U,C)\le \frac{4h(U)}{\log 2}.
\]
\end{lem}
\begin{proof}
Take an integral basis matrix of \(U\cap\Z^m\) and choose
\(r\) independent rows to define \(C\). If the remaining
rows have rank \(j\), pick \(j\) independent ones among
them. Each subset of these \(j\) rows is independent and
extends to a basis using only chosen coordinate rows.
The resulting \(2^j\) maximal minors are distinct and
nonzero integers, so Cauchy--Binet bounds the squared
covolume below by \(2^j\). Projection off \(C\) has rank
\(j\) on \(U\), hence \(d(U,C)=2j\).
\end{proof}

\newpage
\begin{prop}\label{prop:rectangle}
Let \(E=\R^m\), \(F=\R^n\) and give them and \(E\otimes F\)
the standard integer metrics. Let \(A\subseteq E\),
\(B\subseteq F\), and \(S\subseteq E\otimes F\) be rational
subspaces. Write \(d_A=\operatorname{codim}_E A\),
\(d_B=\operatorname{codim}_F B\) and
\[
 J=\dim S-\dim(S\cap(A\otimes F))-\dim(S\cap(E\otimes B))
       +\dim(S\cap(A\otimes B)).
\]
Then \(0\le J\le d_A d_B+\varepsilon\), where
\[
 \varepsilon=\frac{16h(S)+8n h(A)+8m h(B)}{\log2}.
\]
Consequently if \(m,n=O(N)\), \(h(S)=o(N^2)\), and
\(h(A),h(B)=o(N)\), the upper error is \(o(N^2)\).
\end{prop}
\begin{proof}
The two cylinder intersections inside \(S\) intersect
in \(S\cap(A\otimes B)\), so \(J\) is the codimension
of their sum in \(S\). This proves nonnegativity.
Replace \(S,A,B\) by the coordinate planes of
Lemma~\ref{lem:coord}, of the same dimensions.
For coordinate planes the alternating sum counts exactly
the selected coordinate tensors whose two indices are
both removed. Thus it is at most \(d_A d_B\).
In general changing any input of a dimension of intersection
changes that dimension by at most its rank distance.
In a tensor cylinder the corresponding distance is bounded
by the axis distance times the rank of the opposite axis.
The total error is bounded by four times the distance for
\(S\), twice that for \(A\) times \(n\), and twice that for
\(B\) times \(m\). Substitution gives the stated bound.
\end{proof}

For a width calculus in which intersecting with the two
cylinders separately and together subtracts the corresponding
widths, Proposition~\ref{prop:rectangle} bounds the resulting
mixed rank increment by the area of its width rectangle in
the limit. It does not assert such subtraction from
commuting inclusions alone. Both this corollary and the
three-kernel obstruction depend on metric and normalization
hypotheses additional to those in \cite{RH}.

For example, consider a symmetric nonnegative limiting rank function
\(R(x,y)\). If \(R(a,a)=a^2/2\) for some \(a>0\), the upper
rectangle bound on \([a/2,a]^2\) forces
\[
 R(a,a/2)\ge\frac{a^2}{8}+\frac12 R(a/2,a/2).
\]
Thus a model with zero rank at the mixed corner and these
anchor values cannot satisfy the stated low-cost approximation
and subtraction assumptions.

\medskip
\noindent\textbf{Methodology.}
OpenAI ChatGPT assisted with drafting, proof checking and
reference screening. No computer calculations enter the proofs.

\end{document}